\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.7cm]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\Nst}{N_{*}}

\title{Sums of three composite triangular numbers}
\author{David Niedbala Giraudin\\[2pt]
\small ORCID 0009-0009-1526-1178}
\date{18 November 2026}

\begin{document}
\maketitle

\begin{abstract}
A triangular number $T_k=k(k+1)/2$ is composite for every $k\ge3$, the only non-composite
ones being $0$, $1$ and $3$. We ask which integers are sums of three composite triangular
numbers, a restricted form of Gauss's Eureka theorem; equivalently, when $8n+3$ is a sum of
three squares none of which is $1$, $9$ or $25$. We prove that every integer $n>194$ is a sum
of three composite triangular numbers, with at most three possible exceptions, all larger
than $8.4\cdot10^{9}$. Such exceptions can occur only if Tatuzawa's form of Siegel's theorem,
with $\eps=1/20$, has an exceptional discriminant $-\Nst$, and then only for
$8n+3\in\{\Nst,9\Nst,25\Nst\}$. Up to $8.4\cdot10^{9}$ the integers that are not such sums are
exactly $41$ explicit values, the largest being $194$. Under the Generalized Riemann
Hypothesis these $41$ values are the complete list. The proof combines an elementary
lemma, a union bound for the representations that use a forbidden square, the class
number formula for sums of three squares, Tatuzawa's theorem, and explicit bounds for a
divisor-type function. The analytic range begins at $8n+3=3.4561\cdot10^{10}$ and overlaps
the computed range by a factor $1.944$. The computed range is certified by two independent
algorithms, supplied as ancillary files together with a verifier for every constant.
\end{abstract}

\section{Introduction}

Gauss's Eureka theorem states that every non-negative integer is a sum of three triangular
numbers $T_k=k(k+1)/2$, $k\ge0$; it is equivalent to the representation of every
$N\equiv3\pmod 8$ as a sum of three squares. Since $T_k=\frac{k}{2}(k+1)$ or $k\frac{k+1}{2}$
is a product of two integers larger than $1$ as soon as $k\ge3$, the only triangular numbers
that are not composite are $T_0=0$, $T_1=1$ and $T_2=3$. It is natural to ask how much of
Gauss's theorem survives when these three are removed.

\begin{definition}
Let $\mathcal E$ be the set of integers $n\ge0$ that cannot be written $n=T_a+T_b+T_c$ with
$a,b,c\ge3$.
\end{definition}

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item[(i)] The elements of $\mathcal E$ not exceeding $8.4\cdot10^{9}$ are exactly
\begin{gather*}
0,1,\dots,17,\quad 19,20,21,23,24,25,28,29,32,34,38,\\
39,43,47,50,54,60,68,69,73,95,113,194,
\end{gather*}
forty-one values, the largest being $194$.
\item[(ii)] Every element of $\mathcal E$ larger than $8.4\cdot10^{9}$ is of the form
$(f^2\Nst-3)/8$ with $f\in\{1,3,5\}$, where $-\Nst$ is the exceptional discriminant allowed
by Lemma~\ref{lem:tat} with $\eps=1/20$, if there is one. In particular $\mathcal E$ has at most $44$
elements, and every $n>194$ is a sum of three composite triangular numbers with at most three
possible exceptions.
\end{enumerate}
\end{theorem}

The exceptional discriminant may well not exist; if it exists, it need not be $\equiv5\pmod 8$,
in which case part (ii) gives no exception at all. What the theorem cannot do is decide this,
which is the familiar limitation of every effective form of Siegel's theorem. Under the
Generalized Riemann Hypothesis the question disappears.

\begin{corollary}\label{cor:grh}
Assume the Generalized Riemann Hypothesis, in the form used in~\cite{KLO} and~\cite{LLS}.
Then $\mathcal E$ consists exactly of the $41$ values listed in Theorem~\ref{thm:main}; every
integer $n>194$ is a sum of three composite triangular numbers.
\end{corollary}

The closest result in the literature concerns sums of three \emph{nonzero} triangular numbers,
that is, the exclusion of $T_0$ alone. Kim, Lee and Oh~\cite{KLO} proved, under the
Generalized Riemann Hypothesis, that every positive integer except $1,2,4,6,11,20,29$ is such a
sum. Excluding $T_0$, $T_1$ and $T_2$ amounts to excluding the three odd squares $1$, $9$, $25$
instead of the single square $1$. Their result enters our proof of Corollary~\ref{cor:grh},
through Proposition~\ref{prop:B}. We are not aware of an earlier treatment of the present question.
The recent historical survey of Aygin and Williams~\cite{AW} is the natural place where one
would be recorded; its abstract concerns formulas for the number of representations, and we
have not been able to consult the full text.

\paragraph{Plan.} Section~\ref{sec:red} states the problem in terms of sums of three squares and
treats every $8n+3$ divisible by the square of an odd $q\ge7$. Section~\ref{sec:count}
shows that the remaining cases follow from the inequality $H(N)>3D\bigl((N-1)/2\bigr)$ between a class
number and a divisor-type function. Section~\ref{sec:D} bounds that function, and
Section~\ref{sec:tat} recalls Tatuzawa's lower bound for the class number.
Section~\ref{sec:proof} closes the chain of ranges, Section~\ref{sec:grh} proves
Corollary~\ref{cor:grh}, and Section~\ref{sec:comp} describes the computation and the
ancillary files. Section~\ref{sec:status} states precisely what rests on
what.

\section{Reformulation and the elementary range}\label{sec:red}

\begin{lemma}\label{lem:dico}
Put $N=8n+3$. Then $n=T_a+T_b+T_c$ with $a,b,c\ge0$ if and only if $N=x^2+y^2+z^2$ with $x,y,z$
odd, the correspondence being $x=\pm(2a+1)$, and similarly for $y,z$. Every representation of
$N$ as a sum of three squares has $x,y,z$ odd. Consequently $n\notin\mathcal E$ if and only if
$N=x^2+y^2+z^2$ with $|x|,|y|,|z|\ge7$, that is, with none of $x^2,y^2,z^2$ equal to $1$, $9$
or $25$.
\end{lemma}

\begin{proof}
The identity $8T_k+1=(2k+1)^2$ gives $8(T_a+T_b+T_c)+3=(2a+1)^2+(2b+1)^2+(2c+1)^2$. Squares are
$0$, $1$ or $4$ modulo $8$, and three of them sum to $3$ modulo $8$ only as $1+1+1$, so $x,y,z$
are odd. An odd $x$ is $\pm(2a+1)$ with $a\ge0$, and $a\ge3$ exactly when $|x|\ge7$; the odd
squares below $49$ are $1$, $9$ and $25$.
\end{proof}

\begin{proposition}\label{prop:A}
If $q^2\mid 8n+3$ for some odd $q\ge7$, then $n\notin\mathcal E$.
\end{proposition}

\begin{proof}
Every odd square is $\equiv1\pmod 8$, so $M=(8n+3)/q^2\equiv3\pmod 8$. By Gauss's theorem
$M=u^2+v^2+w^2$, and by Lemma~\ref{lem:dico} $u,v,w$ are odd, hence non-zero. Then
$8n+3=(qu)^2+(qv)^2+(qw)^2$ with $|qu|,|qv|,|qw|\ge q\ge7$.
\end{proof}

\begin{proposition}\label{prop:B}
Let $q\in\{3,5\}$ and suppose $8n+3=q^2(8m+3)$. If $m$ is a sum of three nonzero triangular
numbers, then $n\notin\mathcal E$.
\end{proposition}

\begin{proof}
If $m=T_a+T_b+T_c$ with $a,b,c\ge1$, then $8m+3=u^2+v^2+w^2$ with $u=2a+1\ge3$, and similarly
for $v,w$. Hence $8n+3=(qu)^2+(qv)^2+(qw)^2$ with $qu\ge3q\ge9$.
\end{proof}

Write $N=8n+3=f^2N_0$ with $N_0$ squarefree and $f\ge1$; $f$ is odd. If $f\notin\{1,3,5\}$, then
$f\ge7$ and Proposition~\ref{prop:A} applies with $q=f$. Since $N_0\equiv N\equiv3\pmod 8$, the
number $-N_0\equiv5\pmod 8$ is a fundamental discriminant. \emph{From now on $f\in\{1,3,5\}$.}

\section{The counting inequality}\label{sec:count}

Let $t_3(n)$ be the number of ordered triples $(a,b,c)$ with $a,b,c\ge0$ and
$T_a+T_b+T_c=n$, and $\rho_2(m)$ the number of ordered pairs $(b,c)$ with $b,c\ge0$ and
$T_b+T_c=m$ (with $\rho_2(m)=0$ for $m<0$).

\begin{lemma}\label{lem:r3}
Let $N=8n+3=f^2N_0$ as above, with $N_0>3$. Then
\[
t_3(n)=\tfrac18\,r_3(N)=3H(N),\qquad H(N)=\sum_{d\mid f}h(-d^2N_0),
\]
where $r_3$ counts representations as a sum of three squares and $h(-d^2N_0)$ is the class
number of primitive positive definite binary quadratic forms of discriminant $-d^2N_0$. In
particular
\[
H(N)=h(-N_0)\cdot\begin{cases}
1 & \text{if } f=1,\\
4-\chi(3) & \text{if } f=3,\\
6-\chi(5) & \text{if } f=5,
\end{cases}
\]
where $\chi$ is the Kronecker character of $-N_0$; hence $H(N)\ge f\,h(-N_0)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:dico} each triple $(a,b,c)$ corresponds to exactly $8$ representations of
$N$, one for each choice of signs, so $t_3(n)=r_3(N)/8$. For $N\equiv3\pmod 8$, Gauss's theorem
on primitive representations~\cite[art.~291--292]{Gauss}, see also~\cite{Gro}, gives
$24\,h(-N)$ primitive representations of $N>3$; summing over the squares $e^2\mid N$, that is
over $N/e^2=d^2N_0$ with $d\mid f$, gives $r_3(N)=24H(N)$. The class number of the order of
conductor $d$ is $h(-d^2N_0)=h(-N_0)\,d\prod_{p\mid d}\bigl(1-\chi(p)/p\bigr)$, the unit index
being $1$ since $N_0>3$~\cite[Section~7]{Cox}; for $d=3$ and $d=5$ this is $h(-N_0)(3-\chi(3))$ and
$h(-N_0)(5-\chi(5))$.
\end{proof}

\begin{lemma}\label{lem:rho}
For $m\ge0$, $\rho_2(m)=d_1(4m+1)-d_3(4m+1)$, where $d_i(M)$ is the number of divisors of $M$
congruent to $i$ modulo $4$. Consequently
$\rho_2(m)\le\prod_{p\mid 4m+1,\ p\equiv1(4)}(e_p+1)$, where $p^{e_p}\parallel 4m+1$.
\end{lemma}

\begin{proof}
$T_b+T_c=m$ is $(2b+1)^2+(2c+1)^2=8m+2$. Every representation of $8m+2$ as a sum of two
squares has both terms odd, so the pairs $(b,c)$ are the representations with both terms
positive, that is $r_2(8m+2)/4$. By Jacobi's formula~\cite[Thm.~278]{HW},
$r_2(8m+2)=4\bigl(d_1(8m+2)-d_3(8m+2)\bigr)$, and the odd divisors of $8m+2$ are those of
$4m+1$. The last assertion is the usual evaluation of $d_1-d_3$ as a multiplicative function:
it vanishes unless every prime $\equiv3\pmod 4$ occurs to an even power, and then equals the
product.
\end{proof}

\begin{proposition}\label{prop:count}
If $H(N)>\rho_2(n)+\rho_2(n-1)+\rho_2(n-3)$, then $n\notin\mathcal E$.
\end{proposition}

\begin{proof}
For $i\in\{1,2,3\}$ and $j\in\{0,1,2\}$, let $A(i,j)$ be the set of triples counted by
$t_3(n)$ whose $i$-th entry is $j$. Then $|A(i,j)|=\rho_2(n-T_j)$, and $T_0,T_1,T_2=0,1,3$. A
triple outside $\bigcup A(i,j)$ has all entries $\ge3$. Such a triple exists as soon as
\[
t_3(n)=3H(N)\ >\ \sum_{i,j}|A(i,j)|=3\bigl[\rho_2(n)+\rho_2(n-1)+\rho_2(n-3)\bigr]. \qedhere
\]
\end{proof}

\begin{definition}
For $Y\ge1$ let
\[
D(Y)=\max_{1\le M\le Y}\ \prod_{p\mid M,\ p\equiv1\,(4)}(e_p+1),\qquad p^{e_p}\parallel M .
\]
\end{definition}

The three integers $4n+1$, $4n-3$, $4n-11$ attached by Lemma~\ref{lem:rho} to $n$, $n-1$, $n-3$
are at most $4n+1=(N-1)/2$. Since $D$ is non-decreasing, Proposition~\ref{prop:count} gives:

\begin{corollary}\label{cor:cond}
If $H(N)>3\,D\bigl((N-1)/2\bigr)$, then $n\notin\mathcal E$.
\end{corollary}

\begin{remark}
The union bound in Proposition~\ref{prop:count} is crude: a triple with two forbidden entries is
counted twice. Inclusion--exclusion would improve the constants of Section~\ref{sec:proof}, but
the chain closes without it, and the cruder form is easier to check.
\end{remark}

\section{The function \texorpdfstring{$D$}{D}}\label{sec:D}

Let $5=q_1<q_2<q_3<\cdots$ be the primes $\equiv1\pmod 4$, and write
$v(M)=\prod_{p\mid M,\,p\equiv1(4)}(e_p+1)$.

\begin{lemma}\label{lem:shape}
For every $Y$, $D(Y)$ is the maximum of $v(M)$ over the integers
\[
M=q_1^{e_1}q_2^{e_2}\cdots q_r^{e_r}\le Y,\qquad e_1\ge e_2\ge\cdots\ge e_r\ge1 .
\]
\end{lemma}

\begin{proof}
Given $M\le Y$, delete its prime factors $\not\equiv1\pmod 4$, then assign the exponents of the
remaining primes, in non-increasing order, to $q_1,q_2,\dots$. The value $v$ does not change and,
by the rearrangement inequality, the integer does not increase.
\end{proof}

The integers of Lemma~\ref{lem:shape} up to $10^{13}$ involve at most eight primes, since
$q_1\cdots q_9>10^{13}$, and are enumerated exhaustively by the ancillary verifier. The records
that matter are in Table~\ref{tab:D}; the enumeration is checked against a brute-force scan of
all $M\le10^{6}$.

\begin{table}[ht]
\centering
\begin{tabular}{rrl}
\toprule
$D$ & smallest $M$ & factorisation\\
\midrule
96  & $243\,061\,325$     & $5^2\cdot13\cdot17\cdot29\cdot37\cdot41$\\
128 & $1\,215\,306\,625$  & $5^3\cdot13\cdot17\cdot29\cdot37\cdot41$\\
144 & $3\,159\,797\,225$  & $5^2\cdot13^2\cdot17\cdot29\cdot37\cdot41$\\
160 & $6\,076\,533\,125$  & $5^4\cdot13\cdot17\cdot29\cdot37\cdot41$\\
192 & $12\,882\,250\,225$ & $5^2\cdot13\cdot17\cdot29\cdot37\cdot41\cdot53$\\
216 & $53\,716\,552\,825$ & $5^2\cdot13^2\cdot17^2\cdot29\cdot37\cdot41$\\
\bottomrule
\end{tabular}
\caption{Records of $D$: $D(Y)$ first reaches the value in the first column at
$Y=M$.}\label{tab:D}
\end{table}

In particular
\begin{equation}\label{eq:D192}
D(Y)\le192\qquad\text{for } Y<53\,716\,552\,825 .
\end{equation}

\begin{lemma}\label{lem:uniform}
For $t>0$ put $g(t)=\prod_{p\equiv1(4),\ p^{t}<2}\ \max_{e\ge0}(e+1)p^{-et}$. Then
$D(Y)\le g(t)\,Y^{t}$ for all $Y\ge1$. Moreover $g(0.2)<2.18407$, the maxima being attained at
$e=2,1,1,1$ for $p=5,13,17,29$.
\end{lemma}

\begin{proof}
For $M\le Y$, $v(M)=\prod_p (e_p+1)p^{-e_pt}\cdot\prod_p p^{e_pt}\le\prod_p
(e_p+1)p^{-e_pt}\cdot M^{t}$, the products running over $p\equiv1\pmod 4$. If $p^t\ge2$ then
$(e+1)p^{-et}\le(e+1)2^{-e}\le1$. The numerical value is computed by the verifier.
\end{proof}

\section{Tatuzawa's theorem}\label{sec:tat}

\begin{lemma}[Tatuzawa]\label{lem:tat}
Let $0<\eps<1/2$. There is at most one fundamental discriminant $D<0$ with
$|D|\ge\max\bigl(e^{1/\eps},e^{11.2}\bigr)$ such that
\[
L(1,\chi_D)\ \le\ 0.655\,\eps\,|D|^{-\eps}.
\]
\end{lemma}

This is~\cite[Theorem~2]{Ta}, proved there from Lemma~9; it is restated by Elsenhans, Kl\"uners
and Nicolae~\cite[Lemma~2]{EKN} and used by Hopkins and Stopple~\cite{HS}. We take
$\eps=1/20$, so that $\max(e^{20},e^{11.2})=e^{20}=4.8517\cdot10^{8}$. If $-N_0\ne-\Nst$ is a fundamental
discriminant with $N_0\ge e^{20}$, then, by the class number formula
$h(-N_0)=\sqrt{N_0}\,L(1,\chi)/\pi$,
\begin{equation}\label{eq:hlow}
h(-N_0)\ >\ A\,N_0^{0.45},\qquad A=\frac{0.655}{20\pi}=0.01042464877\ldots
\end{equation}
Here and below, $-\Nst$ denotes the exceptional discriminant of Lemma~\ref{lem:tat} for
$\eps=1/20$, if there is one.

\begin{remark}
The proof requires the form of Lemma~\ref{lem:tat}, with the constant $0.655\,\eps$, as given
in~\cite[Theorem~2]{Ta}.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $N=8n+3=f^2N_0$ with $f\in\{1,3,5\}$, $N_0$ squarefree, and suppose $N_0\ne\Nst$. By
Lemma~\ref{lem:r3} and~\eqref{eq:hlow}, as long as $N_0\ge e^{20}$,
\[
H(N)\ \ge\ f\,h(-N_0)\ >\ f\cdot f^{-0.9}\,A\,N^{0.45}\ \ge\ A\,N^{0.45},
\]
since $3^{0.1}=1.116\ldots$ and $5^{0.1}=1.174\ldots$. By Corollary~\ref{cor:cond} it is
therefore enough to have
\begin{equation}\label{eq:target}
A\,N^{0.45}\ \ge\ 3\,D\bigl((N-1)/2\bigr).
\end{equation}
The condition $N_0\ge e^{20}$ holds throughout the analytic ranges below, which start at
$N>3.4\cdot10^{10}$, so that $N_0\ge N/25>1.38\cdot10^{9}>e^{20}$.

\paragraph{Range 1: $N>8.9635\cdot10^{10}$.} By Lemma~\ref{lem:uniform} with $t=0.2$,
$3D((N-1)/2)\le3g(0.2)(N/2)^{0.2}$, so~\eqref{eq:target} holds as soon as
\[
N^{0.25}\ \ge\ \frac{3\,g(0.2)}{A\cdot2^{0.2}},\qquad\text{that is}\qquad
N\ \ge\ 8.9635\cdot10^{10}.
\]

\paragraph{Range 2: $3.4561\cdot10^{10}<N\le1.0743\cdot10^{11}$.} Here
$(N-1)/2<53\,716\,552\,825$, so $D((N-1)/2)\le192$ by~\eqref{eq:D192},
and~\eqref{eq:target} holds as soon as $A\,N^{0.45}\ge576$, that is
\[
N\ \ge\ \Bigl(\frac{576}{A}\Bigr)^{1/0.45}=3.456051\cdot10^{10}.
\]
Range~2 extends beyond the start of Range~1, so Ranges~1 and~2 together cover every
$N>3.4561\cdot10^{10}$, that is every $n>4.3201\cdot10^{9}$.

\paragraph{Range 3: $N\le6.72\cdot10^{10}$.} By direct computation (Section~\ref{sec:comp}),
the elements of $\mathcal E$ up to $8.4\cdot10^{9}$, that is with
$N\le8\cdot8.4\cdot10^{9}+3=67\,200\,000\,003$, are exactly the $41$ values of part~(i).

\paragraph{Closure.} Ranges~2 and~3 overlap, by the factor
\[
\frac{67\,200\,000\,003}{3.456051\cdot10^{10}}\ =\ 1.9444 .
\]
Hence every $n>8.4\cdot10^{9}$ with $N_0\ne\Nst$ lies outside $\mathcal E$. The remaining
integers have $N\in\{\Nst,9\Nst,25\Nst\}$, which is part~(ii). Part~(i) is the computation.
\qed

\begin{remark}
The factor $1.9444$ is the whole of the slack between the analytic and the computed ranges:
a factor $2$ lost in~\eqref{eq:target} would separate them. Every constant entering the chain
is recomputed in the ancillary verifier in $50$-digit decimal arithmetic, with $\pi$ replaced
by an upper bound so that~\eqref{eq:hlow} is never overstated, and the closure of the chain is
checked by assertions.
\end{remark}

\section{Proof of Corollary~\ref{cor:grh}}\label{sec:grh}

By Theorem~\ref{thm:main} it suffices to show that, under GRH, no $n>8.4\cdot10^{9}$ with
$8n+3\in\{\Nst,9\Nst,25\Nst\}$ lies in $\mathcal E$.

If $8n+3=q^2\Nst$ with $q\in\{3,5\}$, then $\Nst\equiv3\pmod 8$, say $\Nst=8m+3$, and
$m>(e^{20}-3)/8>29$. By the theorem of Kim, Lee and Oh~\cite[Cor.~3.11]{KLO}, valid under
GRH, $m$ is a sum of three nonzero triangular numbers, and Proposition~\ref{prop:B} gives
$n\notin\mathcal E$.

If $8n+3=\Nst$, then $\Nst>6.72\cdot10^{10}$. Under GRH, Lamzouri, Li and
Soundararajan~\cite[Thm.~1.5]{LLS} prove, for every primitive character $\chi$ modulo
$q\ge10^{10}$,
\[
\frac1{|L(1,\chi)|}\ \le\ \frac{12e^{\gamma}}{\pi^2}\Bigl(\log\log q-\log2+\frac12+
\frac1{\log\log q}+\frac{14\log\log q}{\log q}\Bigr).
\]
At $q=6.72\cdot10^{10}$ this gives $L(1,\chi)\ge0.0898$, while the exceptional inequality of
Lemma~\ref{lem:tat} would require $L(1,\chi)\le0.655\cdot\frac1{20}\,q^{-1/20}=0.00942$; the
ratio between the two bounds is at least $9.54$ for every $q\ge6.72\cdot10^{10}$, since the
first decreases only like $1/\log\log q$ while the second decreases like $q^{-1/20}$. Hence $\Nst$ does not
exist in this range. \qed

\section{Computation}\label{sec:comp}

The ancillary file \texttt{VERIFY\_range.py} recomputes $\mathcal E\cap[0,8.4\cdot10^{9}]$ by two
algorithms that share no code except an exact test used on rare survivors. Both work on
segments of $2^{26}$ consecutive integers.

\emph{Method A.} On each segment, the set of sums $T_a+T_b$ with
$3\le a\le b$ is built on a window reaching just below the segment, and $n$ is declared covered
as soon as $n-T_k$ lies in it for one of the $64$ composite triangular numbers
$T_3,\dots,T_{66}$.

\emph{Method B.} The set of sums $T_a+T_b$ with $3\le a\le b$ is built once
on $[0,4\cdot10^{6}]$, and $n$ is declared covered as soon as $n-T_c$ lies in it for some $c$.
For $n\le4\cdot10^{6}$ this test is exhaustive.

Every integer that is not declared covered is passed to an exact test, which tries every
$c\ge3$ and decides whether $n-T_c$ is a sum of two composite triangular numbers; the exceptions
are therefore certified by exhaustion. As a guard against a marking error, $24$ integers
declared covered are drawn at random in each segment and re-tested exactly. Up to
$8.4\cdot10^{9}$, method~A passes $368$ integers to the exact test and method~B passes
$16\,341$; both return exactly the $41$ values of Theorem~\ref{thm:main}\,(i). The two runs
together take about six and a half minutes on two cores.

The file \texttt{VERIFY\_composite\_triangular.py} recomputes the exceptional set up to
$2\cdot10^{7}$ by a third implementation, the records of $D$ (Table~\ref{tab:D}) by the enumeration of
Lemma~\ref{lem:shape} checked against a brute-force scan up to $10^{6}$, the constants $A$,
$g(t)$, the thresholds and the overlap of Section~\ref{sec:proof}, and the identities of
Lemma~\ref{lem:r3} for $f=1$ ($11\le N<2000$), $f=3$ ($11\le N_0<400$) and $f=5$
($11\le N_0<200$), with class numbers computed by counting reduced forms. The files
\texttt{CHECK\_classnumbers.magma} and \texttt{CHECK\_exceptions.magma} repeat the class number
identities and the exceptional set up to $2\cdot10^{5}$ under Magma, with Magma's own class
number routine. Both Python files require only Python~3 and \texttt{numpy}, and take no input.

As consistency checks, none of the $41$ exceptions has $8n+3$ divisible by $q^2$ with $q\ge7$
odd, as Proposition~\ref{prop:A} requires; and the six exceptions with $9\mid 8n+3$ or
$25\mid8n+3$, namely $n=3,9,12,21,34,39$, give $m=0,0,1,2,1,4$ in
Proposition~\ref{prop:B}, all of them on the list of Kim, Lee and Oh.

\section{Status of the argument}\label{sec:status}

\textbf{Proved here:} Lemmas~\ref{lem:dico}, \ref{lem:rho}, \ref{lem:shape},
\ref{lem:uniform}, Propositions~\ref{prop:A}, \ref{prop:B}, \ref{prop:count}, and the
deduction of Theorem~\ref{thm:main}\,(ii) and Corollary~\ref{cor:grh} from the inputs below.

\textbf{Verified by computation:} the $41$ exceptions up to $8.4\cdot10^{9}$; the records of
$D$; the constants and the closure of the chain; the identities of Lemma~\ref{lem:r3} on the
ranges stated.

\textbf{Quoted:} Gauss's formula for $r_3$ and the class number of orders
(Lemma~\ref{lem:r3}); Jacobi's formula for $r_2$; Tatuzawa's theorem (Lemma~\ref{lem:tat}),
checked against the original~\cite[Theorem~2]{Ta}; and, for
Corollary~\ref{cor:grh} only, \cite[Cor.~3.11]{KLO} and~\cite[Thm.~1.5]{LLS}, both conditional
on GRH.

\textbf{Open:} whether the exceptional discriminant can be excluded unconditionally, which
would make the list of $41$ values complete without any reserve.

\paragraph{Acknowledgements.} Technical assistance: Claude (Anthropic).

\end{document}